\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\eps}{\varepsilon}
\newcommand{\pr}{\mathbb P}
\title{Local resilience at graphon Hamilton-cycle hitting times}
\author{requirebuzz}
\date{20 December 2026 --- unrefereed preprint}
\begin{document}
\maketitle
\begin{abstract}
We identify the minimum-degree hitting time at which a graphon process contains edge-disjoint Hamilton cycles after adversarial vertex deletions and bounded-degree edge faults, with a prescribed linear forest in the first cycle. The fixed-parameter result allows zero essential minimum row integral. With positive essential minimum row integral the result holds simultaneously up to a sufficiently small graphon-dependent logarithmic threshold.
\end{abstract}
\section{Statement}
Let \(W:[0,1]^2\to[0,1]\) be a symmetric graphon, \(d(x)=\int W(x,y)\,dy\), and \(g(u)=|\{d\le u\}|\). Assume that \(W\) is connected, \(g(u)=o(u)\), and that there are no disjoint sets \(A,B\) of measures \(a,1-2a\), \(0<a\le 1/2\), with \(W=0\) almost everywhere on \(A\times(A\cup B)\). Sample independent uniform latent points. Conditional on them let the independent pair clocks have \(\pr(\tau_{ij}\le p)=pW(x_i,x_j)\) for \(0\le p\le1\); remaining mass is at infinity. This gives uniform ordering of the edges of the sampled graph.

Fix \(s,t,f\ge0\) and \(r\ge1\), all integers. Remove any at most \(s\) vertices and forbid pairs of maximum degree at most \(t\) among the survivors. On the survivors prescribe any linear forest \(Q\) of at most \(f\) edges avoiding the forbidden pairs. Its edges need not have arrived. Require \(r\) edge-disjoint Hamilton cycles, with \(Q\) contained in the first cycle, and with every edge outside \(Q\) arrived and not forbidden. Write \(T_k\) for the minimum-degree-\(k\) hitting time in the original process.
\begin{theorem}
With high probability the first time at which the requirement holds for every such choice is
\[
 T_k,\qquad k=s+t+\max(2r,f+2).
\]
If \(d_*=\operatorname{ess\,inf}d>0\), there is a \(c(W)>0\) for which the assertion holds with high probability simultaneously for all four parameters with \(k\le c(W)\log n\).
\end{theorem}
The theorem of \cite{parent} concerns the unperturbed packing, not the adversarial deletions or prescribed forest. Conjecture 5.2 of \cite{gfkp} asks for the unperturbed single-cycle hitting time.

For necessity, before \(T_k\) choose a vertex of degree less than \(k\). Delete up to \(s\) of its neighbors and forbid up to \(t\) remaining incident pairs. If its remaining degree \(j\) is less than \(2r\), use \(Q=\varnothing\). Otherwise \(2\le j\le f+1\); prescribe a path through its \(j\) neighbors. Its internal vertices are saturated in the first cycle; the two ends must be joined to the chosen vertex, giving a proper short cycle. This works for all sufficiently large \(n\) in the stated ranges.

\section{The low-vertex lists}
Here \(d_*=0\), and \(k\) is fixed. For a small fixed \(\delta>0\), let \(U=\{i:d(x_i)<\delta\}\), \(V=[n]\setminus U\). Expose only the host edges incident with \(U\). Order \(U\) by increasing static degree \(d_i\), and put \(V\) later.
\begin{lemma}[Reserved lists]
With high probability, there is an ordering of \(U\) and a family of lists of exactly \(k\) neighbors for each of its vertices, each target used at most once globally, directed toward \(V\) or later vertices of \(U\). All listed edges are present at \(T_k\). The construction uses no clocks between vertices of \(V\). There is a time \(p<T_k\) with high probability, with \(p=o(1)\) and \(pn/\log n\to\infty\), determined by the low host alone.
\end{lemma}
\begin{proof}
For every fixed \(c>0\), \(n\int e^{-cnd(x)}\,dx=o(1)\) by integration by parts and \(g(u)=o(u)\). The conditionally binomial degree of a fixed point is consequently between one half and twice its expected value for all points simultaneously, and the minimum static degree \(\Delta\) on \(U\) tends to infinity in probability. For any prescribed \(M\), choose \(\delta\) sufficiently small: simultaneously the rank \(i\) in \(U\) is at most \(d_i/M\). Indeed, if this fails, at least \(i\) row integrals are at most \(3Mi/n\). The probability for this count is at most \((en g(3Mi/n)/i)^i\), summable by domination for small \(i/n\), and tending to zero at every fixed \(i\). The size of \(U\) falls in the chosen small range by concentration. For each fixed \(a>0\), a positive fraction of \(U\) has static degree at most \(an\).

Let \(L=\Delta^{.01}\), choose \(w>0\) by \(\sum_{i\in U} e^{-wd_i}=L\), and set \(p=1-e^{-w}\). For a fixed positive \(w\) the sum is \(o(1)\) by the rank inequality, so \(w\to0\). The positive fractions with degrees at most \(an\) show \(wn/\log n\to\infty\), by letting \(a\) be arbitrarily small and using \(L\le n^{.01}\). The number of isolated vertices of \(U\) at \(p\) has mean \(L\) and variance at most \(L+pL^2/(1-p)\), because two indicators share at most one clock. Thus \(p<T_k\) with high probability. No later conditioning on \(T_k\) is used.

Orient the low edges toward later vertices as above. Set \(\mu_i=pd_i\), \(b_i=100+10k+\lceil .001\mu_i\rceil\), and mark \(i\) dangerous when fewer than \(2b_i\) up-edges arrive at \(p\). The clocks owned by different vertices are disjoint. Even after dropping any bounded number of edges from the test, the dangerous probability is \(O_k(e^{-.98\mu_i})\): use the exponential moment with exponent \(-5\) and the lower bound \(d_i-i\) on the number owned. Put \(x_i=e^{-.95\mu_i}\); eventually \(x_i\le e^{-.94wd_i}\), so \(\sum_{i\in S}x_i\le L^{.94}|S|^{.06}\).

A dangerous point reserves its first \(k\) edges in all directions. For distinct centers, requiring danger at all of them and one distinct specified reservation at some centers costs at most a constant times \(\prod_i x_i\), with an extra factor \(1/d_i\) for each specified reservation at \(i\). To see this remove the inter-center and specified clocks. The independent \(k\)-th order statistic \(Z_i\) of the remaining clocks at each center bounds the specified clock from above if it is reserved. For the relaxed danger event \(E_i\),
\[
 \mathbb E[\mathbf 1_{E_i} Z_i]\le
 \pr(E_i)^{49/50}(\mathbb E Z_i^{50})^{1/50}
 \le O_k(x_i/d_i).
\]
The last inequality is the beta moment and \(.98(49/50)>.95\).

The expected number of reservations of a dangerous vertex by another is bounded by \(O_k(L^{.94}\sum_i x_i d_i^{-.94})\). For common targets, the pair with ranks \(i<j\) has at most \(d_i\) shared targets, giving the same bound using \(\sum_{i<j}x_i\le L^{.94}j^{.06}\). Splitting at \(\Delta\) and over doubled ranks bounds both by \(O_k(L^{1.88}\Delta^{-.88})=o(1)\). At every vertex \(i\in U\), at most \(d_i^{1/2}\) of its neighbors are dangerous and at most \(kd_i^{1/2}\) are reserved targets, with high probability. The tenth factorial moments for the neighborhood's number of dangerous centers and for distinct centers reserving into it are respectively bounded by constants times
\[
  \Big(\sum_{j\sim i} x_j\Big)^{10},
 \qquad
  \Big(\sum_j x_j\min(1,d_i/d_j)\Big)^{10}.
\]
The sum in either expression is \(O(L^{.94}d_i^{.06})\), by the subset estimate and rank doubling. Intersect with absence of dangerous-to-dangerous reservations, so the specified clocks for different centers are distinct. The total failure probability is then \(O_k(L^{9.4}\sum_i d_i^{-4.4})=o(1)\).

Expose up-counts to determine the dangerous set, and then all clocks incident to it, to determine the reservations. Conditional on these reveals, remaining up-edges at time \(p\) are uniform subsets of prescribed sizes of the remaining candidate sets. Before the second reveal, a good center loses at least half of its \(2b_i\) edges to dangerous neighbors with probability at most \(4^{b_i}(2d_i^{-1/2})^{b_i}\) on the bound for its number of dangerous neighbors; this sums to \(o(1)\) by \(d_i\ge\max(\Delta,i)\). In particular the second reveal leaves at least \(b_i\) edges per good center on the high-probability event, without an independence assumption about the reserved targets. Place dangerous centers first and then good centers in increasing old rank. At a good center choose \(k\) unused targets, excluding reserved targets and dangerous vertices. The forbidden fraction in its candidate set is at most
\[
 q_i=2\big((k+1)i/d_i+kd_i^{-1/2}\big).
\]
The conditional chance of fewer than \(k\) free targets is at most \(2^{b_i}q_i^{b_i-k}\). For \(i\ge L^2\), \(wd_i\ge\log(i/L)\), and \(\mu_i\ge .49\log i\) eventually. The rank constant can make \(q_i\le e^{-40000}\) in this range. For \(i<L^2\), \(q_i=O_k(\Delta^{-1/2})\). Both sums are \(o(1)\). All dangerous reserves lie before \(T_k\) by definition; all good lists lie before \(p\). This proves the assertions.
\end{proof}

\section{Using lists and protecting paths}
The following two deterministic facts will also be used in the positive-minimum case.
After vertex and pair deletions each surviving list has at least \(\ell=\max(2r,f+2)\) entries. Start color one with \(Q\). Process list centers in order, adding edges to bring their degree to two, avoiding joins in the same path. A target not just selected by the current center has current degree only its degree in \(Q\): no other list has this target and later centers are not processed yet. When \(Q\) has \(f'>0\) edges there are at most \(f'-1\) saturated target vertices and at most one other unsaturated endpoint in the center's path. When \(Q\) is empty all other targets are isolated. Thus there are enough targets. At most two entries in each list were used for color one, including entries already in \(Q\). No other list can use the same edge. Two unused entries per remaining color suffice, under the same order without \(Q\). Every list center is internal to its color's disjoint paths.

For a balanced bipartite block with shore size \(M\), suppose all but at most \(\nu M\) vertices of each shore are ordinary. Pair the remaining vertices by a matching across the shores; its edges stand for already routed paths. Protect this matching and an artificial edge between two ordinary representatives. Assume small-set expansion by a factor at least 20 into ordinary nonrepresentatives for sets of size at most \(\eta M\) on either side, and a real base edge between any opposite sets of size at least \(\eta M\). Also assume each ordinary row misses at most \(O(\nu M)\) ordinary partners in the support of the sprinkling; take \(\nu\ll\eta\). The base is connected by expansion and the cut property. Hall also matches the ordinary vertices after removing the representatives, by applying expansion to a small Hall obstruction or its small opposite complement, and the cut property if both are large.

Take a longest path containing the representative edge, containing every protected edge whose endpoint lies on it, and whose complement has a perfect matching containing all remaining protected edges. It starts at the representative edge by Hall. Fix an endpoint and rotate without cutting a protected edge. All genuine neighbors of reachable endpoints lie on the path: any outside neighbor can be appended with its partner in the complementary matching. For an ordinary nonrepresentative neighbor of the reachable endpoints, the first rotation altering an incident path edge pivots at that neighbor, releasing one of its original path neighbors; if none does, use that pivot when an endpoint reaches it, unless it is already next to that endpoint. Hence the union of these ordinary neighbors is contained in the original predecessors and successors of the reachable endpoints, plus the anchor. Expansion makes the endpoint set larger than \(\eta M\); the cut property then makes it linear. Reverse the roles from each ordinary reachable endpoint to find a linear set on the other shore as well. Subtracting the missing-support and nonordinary pairs still leaves \(\Omega(M^2)\) closing pairs. A closing pair gives a spanning cycle or a shorter cycle. In the latter case use connectedness to reach outside, cut an incident edge not protected, and append the outside vertex and its complementary matching partner. The admissible path grows. The spanning case completes the desired representative path after deleting the artificial edge. The same proof works when there are no matched exceptional pairs and the ordinary block satisfies expansion into its large dense core; boosters are counted just on core endpoints.

\section{Zero essential minimum: residual blocks}
Put \(b=\sqrt{p\log n/n}\), so \(b=o(p)\) and \(bn/\log n\to\infty\). Expose the \(V\)-edges up to \(b\), called base edges. Conditional on the earlier exposure, all weighted cuts are approximated by their means up to \(o(bn^2)\) uniformly, all degrees are \(O(bn)\), and the degrees into finitely many preassigned groups are their means up to \(o(bn)\). These follow from Bernstein and a union over cuts or vertices. Moreover, if each point of a set \(S\) has \(c m b\) edges into its own target set, with fixed \(m/n>0,c>0\), the union of these neighbors has size at least \(D|S|\) whenever \(|S|\le\eta(c,D)m\). A violation needs at least \(c m b|S|/2\) distinct edges into at most \(D|S|\) points. A binomial upper tail beats the \((en/|S|)^{(D+2)|S|}\) possible sets for sufficiently small \(\eta\), since \(bn\gg\log n\). The analogous count gives arbitrary small constant upper bounds on average internal degree divided by \(bn\) for all sufficiently small linearly bounded sets. Bounded-degree removals preserve these conclusions with slack.

We detail the changes to the dense-pair construction in \cite[Sections 4--5]{parent}. The weighted graph has a robust near-cover cut property: for each fixed lower bound on the two set sizes, their sum at least \(1-\rho\) forces a positive lower bound on the cut if \(\rho\) is sufficiently small. In the graphon this follows by weak compactness and compactness of the integral operator. Two limiting zero-cross supports with sizes summing to at least one would either disconnect the graphon or, using their intersection and a subset of their union, give the prohibited \(A,B\). Sampling and step approximation transfer it to the weighted matrix. The same property holds on \(K=\{d\ge u\}\) for sufficiently small constant \(u\): two macroscopic sets inherit the cut bound of \(W\); for a smaller side of measure \(z\), at least half have row integral at least \(10z\), by \(g(10z)=o(z)\). If \(z\ge u/20\), the missing mass of the other side across \(K\) and outside \(K\) is at most \(2z\); if \(z<u/20\), use the minimum row integral into \(K\), at least \(0.9u\).

Choose disjoint positive-measure regions \(P_A,P_B\) of \(K\) with all but a fraction \(\nu\) of each row's opposite targets satisfying \(W\ge h_0>0\). Existence follows from an arbitrarily dense rectangle in a positive-measure level set and removal of poor rows and columns. Iterating \(S\mapsto\{x\in K:\int_S W(x,y)\,dy\ge\theta\}\) from either region reaches \(K\) in a fixed number \(L_0\) of steps for sufficiently small fixed \(\theta>0\): the robust cut bound guarantees uniform growth until the complement is small, then the minimum row integral applies.

Choose \(\delta=u2^{-J}\) for a large fixed \(J\). Allocate disjoint routing reservoirs before the base exposure: at level \(j<J\) use density \(\omega2^{-j/2}\), and for each of the next \(L_0\) steps use density \(\omega/L_0\). Take \(\omega\) small. List targets form a known set of size at most \(k|U|\), negligible against \(\delta n\) by increasing \(J\). In each color route the two ends of every path toward opposite regions. At level \(j\), a current endpoint with \(d\ge z=2^j\delta\) has weight at least \(c\omega2^{j/2}\delta n\) into the next layer's points of \(d\ge2z\): the discarded population has measure \(g(2z)<z/10\). Subtract the known possible endpoints and the bounded designated vertices. Base concentration and small-set expansion, followed by Hall, give disjoint extensions, since there are \(O(|U|+f)=o_{J\to\infty}(\delta)n+o(n)\) endpoints. Then use the \(L_0\) layers and the preceding reverse reach sets in exactly the same Hall construction. Choose two ordinary shores of \(\lfloor\kappa\delta n\rfloor\) points beforehand in the two target regions, outside reservoirs and possible endpoints, with small fixed \(\kappa>0\). Uniform subsampling preserves the rowwise support guarantee. Balance after the bounded deletions. Append the corresponding path ends and represent each routed path by a protected edge between the shores. These added endpoints occupy at most a \(\nu\)-fraction per shore. The base estimates give the small-set expansion and large-cut assumptions of the protected rotation argument. This gives a single special block.

Let \(Y\) be the remaining points of \(V\) after the routed paths and special block have been removed and designated deletions made. All the removed points lie in the prechosen reservoirs, known list targets, two fixed ordinary sets and \(O(s+f)\) additional positions. The reservoir union has small fixed mass \(\Omega\) and removes weight at most \(\Omega d(x_i)n+o(n)\) per row. The other losses total at most \(((k+1)(g(\delta)+o(1))+2\kappa\delta)n+O(s+f)\). Thus for every \(v\in V\) the residual weighted degree is at least \(0.8d(x_v)n\) and base degree into \(Y\) at least \(0.7\delta bn\), the latter tested on the prechosen smaller set excluding all possible removals. The same near-cover cut property holds for the induced matrix uniformly in \(Y\): use the original weighted cut for two macroscopic sides, and the \(10z\) row bound for small sides. A sufficiently small support threshold \(h'>0\) retains the property in \(\mathbf1_{\{W\ge h'\}}\) by first treating sets of fixed size at least \(\delta n/1000\), then bounding near-complements by the residual row sums.

Use the equal-cell decomposition, near-complete paired cores, connector and capacitated Hall construction from \cite[Sections 4--5]{parent}, with the following quantitative changes to handle adaptive \(Y\). Approximate the indicator support on \(Y\) by a fixed finite step matrix; refine into equal-size cells (up to one point), splitting type remainders into a small fraction of mixed cells. For any fixed small \(\xi\), pairs with mean at least \(1-\xi^5\) match all but \(\xi\) of the cells on each side. Otherwise Hall gives nearly covering opposite sets made of cell unions, each of size at least \(\xi/2\) in relative units and consisting entirely of poor cell pairs. The total support mass of such pairs is controlled by the approximation error, since for a cell average \(z\), the \(0/1\) absolute error is \(2z(1-z)\). This contradicts the cut margin. Color \(Y\) into reservoir \(R\), reach layers and bulk shores, prune each paired core of the points with too many unsupported opposite targets, and retain all unassigned points as movable.

The coloring is taken after the base is known. For each fixed \(Y\), uniform random coloring preserves the relative type frequencies and all base degrees into \(R\) by concentration. To preserve cut margins, first fix the leaf-size threshold, cut margin, reservoir fractions, and number of reach layers. Only then use a second, finer approximation to the support matrix. If the smallest group has relative size \(\pi>0\), take its \(L^1\) error \(\eps\) much less than \(\pi^2\) times the cut margin. On a pair of groups the normalized error is \(O(\eps/\pi^2)+o(1)\). In the step matrix replicate both subsets by their within-type masses in \(Y\) with rounding error \(o(1)\); they can overlap. Thus each required cut retains a positive margin. This argument permits separate deterministic selection for each realized \(Y\) using only exposed edges. It neither needs a coloring simultaneously for every \(Y\), nor lets a fixed approximation error masquerade as \(o(1)\).

A target core contains at least a fixed fraction \(\lambda\) of support-neighbors of the point. Uniformly for each possible core, at most \(o(n/\log n)\) vertices satisfying that target test have too few base edges into it. Indeed \(\lceil\theta n/\log n\rceil\) deficient points would give a cut with a fixed relative lower deviation from a mean at least \(c b n|S|\), beating the \(4^n\) set choices for every fixed \(\theta>0\). There are finitely many cores. Start with the union of deficient points, then add a point whenever its degree into the remaining \(R\) or any remaining target core sinks below half the guaranteed bound. The small-set internal-edge estimate prevents this bad set from doubling: every added point sends \(\Omega(bn)\) edges into the earlier set. Split \(R\) so that all points have many neighbors in its first half, and good points and special representatives into surviving points of its second half. Special representatives exist by the degree bound into \(R\) and the negligible cardinality of the closed bad set. Peel the bad set by small internal degree, assign each vertex two globally distinct Hall targets in the first half that are outside the set or already peeled, and process in reverse peeling order, taking only the edges needed for degree two. The resulting paths have good endpoints. In fact the edges are directed toward later vertices or external targets, with indegree at most one, so no undirected cycle is possible.

Connect these paths and all artificial representative paths cyclically by the connector construction of \cite[Section 5.1]{parent}. Its sparse-tree expansion is into the surviving second half of \(R\), and its linear leaf sets are measured relative to all of \(R\), not relative to an assumed cut property of the pruned half. The transferred group cut and the reach layers connect the leaf sets. The two choices of layer counts give either parity. There are \(o(n/\log n)\) paths, so the \(O(\log n)\)-length connections occupy \(o(n)\) points. Reserve a parity making the residual ordinary allocation even; special-block vertices were already excluded from \(Y\). Finally apply the capacitated Hall argument of \cite[Section 5.2]{parent} to the unassigned surviving points and their original target cores. The at most \(o(n)\) moved connector points and bad core points fit in its strict margins. More explicitly, a Hall failure leaves opposite macroscopic portions of the movable set and its slots with no eligible pair. Replacing slots by their corresponding opposite cores, these portions have relative sizes summing to at least \(1-o(1)-O(\xi/\alpha)\), where \(\alpha\) is the fixed reservoir fraction. The inherited cut lower bound is incompatible with the failed target tests when \(\lambda\), then \(\xi/\alpha\), are sufficiently small. Each assigned point has a base degree lower bound into its surviving target core by closure of the bad set. The ordinary blocks now have the small-set expansion, large base cuts, and almost complete core rows needed by the rotation argument. Together with the special block they have spanning representative paths after sprinkling. Expanding the protected edges and using the cyclic connectors gives each color's Hamilton cycle.

For fixed adversarial data, select all constructions deterministically from the base, the low exposure and previous probes. Each unfinished block has \(\Omega(n^2)\) supported booster pairs. Avoid the forbidden pairs, \(Q\) outside its prescribed use, previous colors and tested pairs. At least \(\zeta n^2\) fresh probes remain unless finished, for a sufficiently small fixed \(\zeta>0\). Each succeeds in \((b,p]\) with conditional probability at least \(\min(h',h_0)p/2\). Each success closes or increases a path, so at most \(O(rn)\) are needed, and failure has probability \(\exp(-\Omega(n^2p))\). All adversarial data number \(\exp(O(n\log n))\), absorbed because \(pn/\log n\to\infty\). Previously chosen color edges cost only bounded degree. Crucially we intersect with \(p<T_k\) at the end; no untested clock has been conditioned on \(T_k\).

\section{Positive essential minimum: logarithmic range}
Now \(d_*>0\). Use the static partition and admissible support of \cite[Section 4]{parent}, independent of the clocks. Let \(p_0=\log n/(4n)\), \(p_\pm=(1\pm\eps)\log n/(d_* n)\), and \(k_*=\lfloor c\log n\rfloor\). Choose all geometric, reservoir and expansion constants first, independent of \(c\). In the graph at \(p_0\), call a vertex dangerous if it fails a specified lower-degree bound into its reservoir or an eligible core, as in the cited preparation. All means have constant slack, so the probability is at most \(n^{-a}\) for a fixed \(a>0\), even after ignoring any fixed number of incident edges. Thus \(|D|\le n^{1-a/2}\) with high probability. For fixed \(K\) with \(Ka>4\), every vertex has at most \(K\) dangerous points within distance two at \(p_+\). Indeed a violating rooted tree has at most \(2K\) edges; removing its internal pairs from the danger tests makes them independent and bounds the expected count for a fixed shape by \(O(n(\log n)^{2K}n^{-aK})\).

Call a dangerous point critical if its degree at \(p_-\) is at most \(10(k_*+1)(K+1)\). Its probability, also with any fixed number of pairs ignored, is at most \(n^{-1+3\eps}\): the empirical mean is at least \((1-\eps-o(1))\log n\), and a fixed negative exponential moment has exponent arbitrarily close to this mean in absolute value. Then take \(c\) small enough for the threshold cost to be at most \(\eps\log n/3\). Counting paths of length at most three by ignoring their internal pairs in both endpoint tests shows that no critical vertex is within distance three of another dangerous vertex, since \(n^{3\eps-a}\log^3 n=o(1)\). Take \(\eps\ll a\). The same negative exponential estimate with mean at least \((1+\eps-o(1))\log n\) gives minimum degree \(k_*\) at \(p_+\). A positive fraction of points have row integral at most \((1+\eps/4)d_*\), and their empirical row means stay uniformly within \(o(1)\). Their expected number of isolated points at \(p_-\) tends to infinity. The joint isolation ratio of two points is at most \((1-p_-)^{-1}\), yielding isolation with high probability and hence \(T_k\in(p_-,p_+]\) for every \(1\le k\le k_*\).

Expose the base and then the clocks incident to the dangerous vertices. Reserve the first \(k_*\) edges at every critical vertex up to \(p_+\); all targets are safe and distinct by separation. Other dangerous vertices have enough edges at \(p_-\) to reserve \(k_*\) edges greedily avoiding dangerous points and previously used targets, since each center sees conflicts from at most \(K\) other nearby dangerous centers. For the requirement at \(T_k\), use the first \(k\) entries of these lists. The deterministic list assembly gives paths containing the prescribed forest in color one. Excluding all dangerous vertices, their reserved targets, deleted points and prescribed vertices from the auxiliary reservations takes away at most \(O_K(c\log n)+O(1)\) base neighbors per vertex, including local forbidden edges and previously completed cycles. In fact a base neighbor that is a reserved target lies within distance two of its center in the graph at \(p_+\). Each color has \(O(|D|+f)\) path components, and the reservoir connections use \(o(n)\) vertices. Large cuts lose at most \(O(cn\log n)\) edges, compared with the preselected margins of order \(n\log n\). With \(c\) sufficiently small, the same reservoir, capacity and rotation steps of \cite[Sections 4--5]{parent} apply with their intact slack. No special routed block is needed, since the dangerous set is already \(o(n/\log n)\).

To make sprinkling uniform over the adversary, condition only on the base and clocks incident to \(D\), not the local or hitting-time events involving still-hidden clocks. Fix deletions, \(Q\), and the known forbidden edges. For each possible set \(J\) of still-hidden forbidden pairs actually present by \(p_+\), condition additionally on the presence of these pairs alone by \(p_+\). The remaining clocks stay independent. All colors use fresh pairs in the same interval \((p_0,p_-]\), with \(J,Q\), forbidden base edges and all earlier trials excluded. Whenever the construction has passed its deterministic prerequisites and is incomplete, there are \(\Omega(n^2)\) supported pairs. At least \(\zeta n^2\) trials are possible unless completed; each has conditional success probability \(\Omega(\log n/n)\), whereas at most \(O(cn\log n)\) successes are needed. By making \(c\) smaller again the failure probability is \(\exp(-c_1 n\log n)\) with fixed \(c_1>0\). A construction with false deterministic prerequisites need not be run; the global high-probability events ensure those prerequisites at the end.

The reveal contains at most \(C n\log n\) known edges by \(p_+\), with high probability. For fixed revealed data, choices of their forbidden subset cost \(\exp(O(c\log(C'/c))n\log n)\) since its size is at most \(cn\log n\). Weight every hidden \(J\) by its conditional occurrence probability; the sum of weights is at most
\[
 \sum_{j\le cn\log n}\binom{n^2}{j}(C\log n/n)^j
 \le \exp\!\big(O(c\log(C'/c))n\log n\big).
\]
Choices of removed vertices, \(Q\) and parameters cost only \(\exp(O(\log^2 n))\). Choose \(c\) so all these costs are absorbed by the failure exponent. Forbidden nonedges at the hitting time have no effect other than disjointness from \(Q\); dropping them in the construction weakens no requirement. Finally intersect the uniform success event with the unconditioned high-probability geometric, local and time events.

The dependence of \(c\) on \(W\) is essential. Give each half of the space weight one internally and give the cross cut constant weight \(\rho>0\). For any proposed universal \(c>0\), take \(t=\lfloor(c/2)\log n\rfloor\), \(r=1,s=f=0\). At a deterministic time \(D\log n/n\) with \(D\) fixed large, minimum degree is at least \(t+2\) with high probability using the internal edges. Choosing \(\rho\) sufficiently small makes the maximum cross degree at that time at most \(t\), by the binomial bound and a union over vertices. The same maximum bound holds at \(T_{t+2}\), so deleting the cross cut disconnects the graph. This graphon satisfies all three hypotheses.

\noindent AI tools used: ChatGPT
\end{document}